\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,booktabs,geometry,fancyhdr,xcolor}
\usepackage{hyperref}
\definecolor{navy}{HTML}{163650}
\definecolor{blue}{HTML}{155D7E}
\hypersetup{pdftitle={Sharp fifth- and sixth-moment widths on the probability simplex},pdfauthor={Atsuo Sadahiro},colorlinks=true,linkcolor=blue,urlcolor=blue,citecolor=blue}
\allowdisplaybreaks[2]
\newcommand{\term}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\aside}[1]{\par\medskip\noindent #1\par\smallskip}
\newcommand{\R}{\mathbb R}
\newcommand{\pow}[2]{#1^{[#2]}}
\DeclareMathOperator{\sgn}{sgn}
\newcommand{\MM}{M_{m,r}}

\newcommand{\hi}{\lambda_+}
\newcommand{\lo}{\lambda_-}
\newtheorem{theorem}{Theorem}

\title{\color{navy}\bfseries Sharp fifth- and sixth-moment widths\\on the probability simplex}
\author{Atsuo Sadahiro\\\small Independent Researcher\\\small ORCID \href{https://orcid.org/0009-0007-0245-0426}{0009-0007-0245-0426}}
\date{\small 15 December 2026\qquad v1.0.0}
\begin{document}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{0pt}{-3.2ex plus -1ex minus -.2ex}{1.2ex}{\normalfont\Large\sffamily\bfseries\color{navy}}}
\renewcommand\subsection{\@startsection{subsection}{2}{0pt}{-2.4ex}{1ex}{\normalfont\large\sffamily\bfseries\color{navy}}}
\makeatother
\raggedbottom
\begin{center}
{\LARGE\sffamily\bfseries\color{navy} Sharp fifth- and sixth-moment widths\\on the probability simplex\par}
\medskip Atsuo Sadahiro \quad Independent Researcher\\
\href{https://orcid.org/0009-0007-0245-0426}{ORCID 0009-0007-0245-0426}\quad 15 December 2026
\end{center}
\term{Abstract}
How different can the next power sum of two probability vectors be if all lower power sums agree? We maximize this difference over both the observed data and the vectors realizing them. For every order $r\ge2$ and dimension $m\ge r$, a maximizing pair has exactly $r$ distinct positive coordinates in its combined support. They alternate between the two vectors. A constrained second variation based on interpolation excludes a split within any alternating group. We reduce the width to a maximum over integer compositions, prove strict growth in the dimension and show that the maximizing profiles eventually stabilize up to a growing first block. The width then has a convergent expansion in the reciprocal dimension. We express its first correction in terms of the limiting mass carried by the growing block. For orders five and six we identify the unique maximizing pair up to permutations and exchange in every admissible dimension. Its multiplicities change at dimensions thirteen and eleven, respectively. These two classifications use a finite certificate checked by integer and rational arithmetic.
\par
\section{The longest vertical fiber}

Let $p_j(X)=\sum_i x_i^j$ and $e_j(X)=[t^j]\prod_i(1+t x_i)$. For $m\ge r\ge2$, define
\[
 \MM=\max\left\{\frac{|p_r(X)-p_r(Y)|}{r}\ \middle|\
 \begin{array}{l} X,Y\in\R_{\ge0}^{m},\quad p_1(X)=p_1(Y)=1,\\
 p_j(X)=p_j(Y)\quad (2\le j<r)
 \end{array}\right\}.
\]

Here and below $x^{[k]}$ denotes $k$ copies of $x$. We set $M_{m,r}=0$ when $m<r$, since the lower observations then determine the monic polynomial of the coordinates. The maximum exists by compactness.

\begin{theorem}[Sharp pairs, computer-assisted]\label{main}
For each $m\ge r$ and $r\in\{5,6\}$ the maximizing pair is unique up to permutations within the two lists and exchange. The lists are as follows.
\begin{align*}
 r=5:\quad X&=(\pow{0}{m-k-2},\pow{a}{k},\pow{b}{2}),&
 Y&=(\pow{c}{m-3},\pow{d}{2},e),\\
 r=6:\quad X&=(\pow{0}{m-k-3},\pow{a}{k},\pow{b}{2},e),&
 Y&=(\pow{c}{m-4},\pow{d}{2},\pow{g}{2}).
\end{align*}
At order five, $k=2$ for $5\le m\le12$ and $k=3$ for $m\ge13$.
At order six, $k=2$ for $6\le m\le10$ and $k=3$ for $m\ge11$.
The two unit sums and the matched powers determine the positive values uniquely in the order $c<a<d<b<e$ or $c<a<d<b<g<e$, respectively. If $z$ counts the zeros and $v_i$ are the distinct positive values in increasing order, then
\[
 M_{m,r}=\frac{z}{r}\prod_{i=1}^r v_i,\qquad p_r(X)-p_r(Y)=(-1)^r rM_{m,r}.
\]
\end{theorem}

\begin{table}[ht]
\centering
\begin{tabular}{crrrr}
\toprule
$r$ & $m$ & $10^6 W_2$ & $10^6 W_3$ & $10^6(W_3-W_2)$\\\midrule
5 &12 &57.631766&57.041735&$-0.590031$\\
5 &13 &58.068464&58.093232&$+0.024769$\\
5 &$\infty$ &61.872845&66.938359&$+5.065513$\\\midrule
6 &10 &1.773891&1.758164&$-0.015727$\\
6 &11 &1.800369&1.826777&$+0.026408$\\
6 &$\infty$ &1.950051&2.186901&$+0.236850$\\\bottomrule
\end{tabular}
\caption{Widths of the two displayed families at fixed $k$ around the switch and at the limit. Each entry is rounded independently. Here $W_k$ denotes the width of the displayed pair with multiplicity $k$. The proof compares every surviving rival.}
\end{table}

\term{Geometry and related work}
For the map $X\mapsto(p_2,\ldots,p_r)$ on the probability simplex, $rM_{m,r}$ is the length of the longest vertical fiber in the image. Acevedo, Blekherman, Debus and Riener \cite[Theorem 2.4 and Proposition 2.15]{vandermonde} describe boundary multiplicities, uniqueness of sorted boundary representatives and the interval structure of vertical fibers. Related descriptions arise for the joint range of R\'enyi entropies \cite{harremoes}. A strictly monotone change of last coordinate preserves extremizers on each fixed fiber up to orientation, but can change which fiber is longest. Hyperbolic polynomial slices give related multiplicity criteria for extrema \cite{lien}. Here the root coordinates are nonnegative and zero counts enter the optimization.

The fourth-order calculation in \cite{four} treats the same global objective at $r=4$. The question left by a boundary description is which two endpoints, over all choices of the common data, maximize their separation. Our argument studies both lists on a single constraint manifold. The decisive identity in Section~3 uses the multiplicity at the first positive value to force strict positivity of a second variation. It also applies when a stationary level has a multiple root. Sections~2--5 are analytic. Sections~6--8 give the two finite classifications and the reproducible comparisons.

\section{Stationary levels and alternation}
\term{Normalization}Compactness gives a maximizer. A small constant shift of the monic polynomial of $r$ distinct positive roots of sum one preserves the first $r-1$ elementary coefficients and changes the last. The roots remain positive and simple. Padding both lists by zeros proves $\MM>0$ for $m\ge r$ and monotonicity in $m$. For $m<r$ the width vanishes.

Delete any common zeros at a maximizer. Its new length $n$ satisfies $r\le n\le m$, with the same maximal value by padding. No common positive value $b$ is possible. If $b<1$, delete it and divide both lists by $1-b$, which strictly increases the width after padding. A shared $1$ gives zero width. If both lists are positive, subtract their joint minimum $a_0$ and divide by $1-na_0$. Translation preserves the power difference by the binomial theorem and scaling strictly increases it. Equality $na_0=1$ would force zero width. Name the list with zeros $X$ and the positive list $Y$.

\term{Counting alternations}The signed counting measure of $X-Y$ annihilates degrees $0,\ldots,r-1$. Thus there are at least $r$ sign changes on its ordered support, including zero. Otherwise the product of linear factors separating its successive sign blocks, with suitable overall sign, has strictly positive integral and degree at most $r-1$. We also use this argument for step functions, ignoring intervals of zero value.

Group consecutive distinct positive values from the same list. There are at least $r$ positive groups. On the face with the zero entries held fixed, both sum constraints and the $r-2$ matched power constraints have rank $r$. Indeed a row dependence gives a polynomial of degree at most $r-2$ without constant term, constant separately on the two lists of positive entries. Different levels force at least $r-1$ crossings of their midpoint. Equal levels force a constant polynomial by interpolation. In either case only the zero dependence is possible.

\term{Oriented signs}Give sign $s=+1$ to the list of larger raw $p_r$ and sign $s=-1$ to the other. Maximize the signed difference divided by $r$. Lagrange multipliers give
\[
 f(t)=t^{r-1}-\sum_{j=2}^{r-1}\lambda_j t^{j-1},
 \qquad f(v)=\lambda_s\quad\text{at each occupied positive value }v.
\]
Multiplying by each entry and subtracting gives $H=\hi-\lo=r\MM>0$. Thus $f-(\hi+\lo)/2$ has exactly $r-1$ simple roots in the intervening gaps and there are exactly $r$ positive groups. Since the zero atom belongs to $X$, obtaining $r$ changes with just $r$ positive groups forces the first group to belong to $Y$. The last group has sign $+1$ because the monic midpoint polynomial is positive to the right of its last root. This fixes $s_X=(-1)^r$. By Rolle's theorem all roots of $f'$ lie strictly between consecutive midpoint roots. Each outer group therefore consists of one value.

\term{Constrained Hessian}To make the multiplier convention explicit, put
\[
 G(t)=t^r/r-\sum_{j=2}^{r-1}\lambda_j t^j/j .
\]
On the positive coordinates the Lagrangian, up to an additive constant, is the sum of $s(G(t)-\lambda_s t)$ over entries of sign $s$. Its gradient vanishes and its Hessian is diagonal with entries $s f'(t)$. On any feasible curve, the second derivative of the oriented objective at this point therefore equals the Hessian quadratic form in the velocity.

\term{Repeated entries}Two equal positive entries allow a tangent changing them at velocities $1,-1$. Every tangent is realized on the smooth constraint manifold by the rank assertion. The constrained second derivative in this direction is $2s f'(v)$, hence
\[
 n_v\ge2\quad\Longrightarrow\quad s f'(v)\le0
\]
for multiplicity $n_v$. In particular, the last value occurs once since $f'$ is positive to the right of the last midpoint root.

\section{A second variation excludes split groups}
Let $z$ count the zeros of $X$ and $p$ the copies of the first positive value $c$ in $Y$. For the trimmed pair put $D(t)=\#\{X_i\le t\}-\#\{Y_i\le t\}$. Integration yields
\[
 \int_0^1 t^jD(t)\,dt=\frac{p_{j+1}(Y)-p_{j+1}(X)}{j+1}=0
 \quad(0\le j\le r-2).
\]
The function starts at $z>0$ and ends at zero. At the ends of the successive groups $D$ attains its successive minima and maxima, since each group changes $D$ in one direction. The last group ends at zero and cannot reverse the sign. At most $r-1$ reversals are possible, one for each earlier group. Equality requires that the first $r-1$ extrema have strictly alternating signs starting negative. Indeed a zero extremum only touches zero and the next group moves in the opposite direction. The integral identities and the sign test force equality. In particular $p>z$ and $p\ge2$. Also $s_Y f'(c)<0$ since the midpoint polynomial crosses away from this first level with nonzero derivative of opposite sign throughout the first outer interval.

\begin{theorem}[Support of a maximum]There are exactly $r$ distinct positive values after trimming. In increasing order they alternate between $Y$ and $X$.\end{theorem}

\term{Proof}Let $V$ be the set of distinct positive values, $N=|V|$. Suppose $N\ge r+1$. Define
\[
 Q(t)=\prod_{v\in V}(t-v),\qquad
 P(t)=(f(t)-\hi)(f(t)-\lo),\qquad T=P/Q .
\]
Each value is a root of $P$, so $T$ is polynomial even if an occupied value is a multiple root. For $v\in V$ its list sign is $s_v$. We have $P'(v)=s_v H f'(v)$ and
\[
 \sum_{v\in V}\frac{P'(v)}{Q'(v)^2}
 =\sum_{v\in V}\frac{T(v)}{Q'(v)}=0. \tag{1}
\]
Indeed $\deg T=2r-2-N\le N-2$. The second sum is the coefficient of $t^{N-1}$ in the Lagrange interpolant of $T$. If $N>2r-2$ divisibility is already impossible.

Give every copy of $v$ velocity $s_v/(n_v Q'(v))$. The same interpolation identity annihilates all polynomials of degree $\le r-1\le N-2$. With the constant and $f$ it forces $\sum_{s_v=+1}1/Q'(v)=\sum_{s_v=-1}1/Q'(v)=0$ since the levels differ. This preserves both sums to first order. For $2\le j<r$ the derivative of the signed $j$th power difference divided by $j$ is
\[
 \sum_{v\in V} s_v n_v v^{j-1}\frac{s_v}{n_v Q'(v)}
 =\sum_{v\in V}\frac{v^{j-1}}{Q'(v)}=0 .
\]
The direction is therefore tangent on the face with zeros fixed. In particular the second-order test applies even though the original pair is on the boundary of the simplex.

The constrained second derivative, multiplied by $H$, is therefore
\[
 \sum_{v\in V}\frac{P'(v)}{n_v Q'(v)^2}
 =\sum_{v\in V}\left(\frac1{n_v}-1\right)\frac{P'(v)}{Q'(v)^2}>0. \tag{2}
\]
The equality uses (1). Each repeated value contributes a nonnegative term by Section 2. The term at $c$ is strictly positive. This contradicts maximality. In particular the argument never divides by $f'(v)$ at a tangency. \hfill$\square$

\section{Integer profiles and ordered realizations}

\term{Multiplicity profiles}Write the positive values as $v_1=c<\cdots<v_r$. The signed count $D$ on the $r$ intervals from $0$ to $v_r$ has heights $(-1)^i h_i$, $0\le i<r$. The $h_i$ are positive integers. The jumps give
\[
 z=h_0,\qquad n_i=h_{i-1}+h_i\ (1\le i<r),\qquad
 n_r=h_{r-1}=1,\qquad n=\sum_{i=0}^{r-1}h_i . \tag{3}
\]
For the last equality sum the multiplicities in either list. Thus a profile specifies all multiplicities. Conversely any positive heights with $h_{r-1}=1$ define the corresponding weighted problem, allowing real counts.

\term{Partition lemma}Fix $b_0,\ldots,b_j>0$ and weight $w(t)=1$ or $w(t)=t$. There are unique knots $0<t_1<\cdots<t_j<1$ such that the step function with values $(-1)^i b_i$ on the successive intervals annihilates degrees $<j$ against $w(t)\,dt$. The knots depend real analytically on the heights.

For $j=0$ there is nothing to choose. At equal heights existence also follows from the Hobby--Rice theorem \cite{pinkus}. For a direct proof, minimize $\int_0^1 |R|w$ over monic degree-$j$ polynomials. The integral is a norm on the finite-dimensional polynomial space, so a minimizer exists by coercivity. Differentiating in the lower coefficients by dominated convergence gives the required orthogonality of $\sgn R$. The sign test forces $j$ interior changes. Orient the sign to start positive. If $R_1,R_2$ are two monic knot polynomials, $(\sgn R_1-\sgn R_2)(R_1-R_2)$ integrates to zero against $w$ by orthogonality. It is positive wherever the signs disagree off the roots. This forces identical knots.

For positive heights, column $i$ of the Jacobian with respect to the knots is
\[
 (-1)^{i-1}(b_{i-1}+b_i)w(t_i)(1,t_i,\ldots,t_i^{j-1})^\top .
\]
The Jacobian determinant is a nonzero multiple of the Vandermonde determinant. Along any compact segment of positive heights a boundary collision would leave a nonzero step with fewer than $j$ changes, impossible. Thus the solution set over the segment is compact. Local invertibility makes each fiber finite and locally persistent, and compactness excludes additional solutions entering from elsewhere. The count is constant along the segment from equal heights. The analytic implicit function theorem completes the proof.

\term{Application}Use $j=r-1$, $w=1$ and heights $h_i$, initially setting $v_r=1$. Integration gives equality of moments through degree $r-1$, and a unique dilation restores both unit sums. The width is strictly positive. In fact the signed sum of $\prod_{i=1}^r(t-v_i)$ over $X-Y$ equals the raw power difference because all lower powers cancel. Only the zero term remains. Hence
\[
 W=\frac{h_0}{r}\prod_{i=1}^r v_i .\tag{4}
\]
The weighted integrals and product formula remain valid for the real profiles.

\term{Exact base width}At $m=r$, trimming is impossible and (3) forces every height to be one. For $j=0,\ldots,r-1$ set
\[
 x_j=\frac{1-\cos(2\pi j/r)}{r},\qquad
 y_j=\frac{1-\cos((2j+1)\pi/r)}{r}.
\]
The arguments interlace after reflection into $[0,\pi]$, giving the required multiplicities, with the endpoints single. The sums equal one. Averaging over either grid kills all frequencies $1,\ldots,r-1$, so the lower moments agree. In $(1-\cos\theta)^r$ the only term whose averages differ is $(-1)^r2^{1-r}\cos(r\theta)$. Its two cosine averages are $1$ and $-1$. By uniqueness within the sole profile,
\[
 M_{r,r}=\frac{2^{2-r}}{r^r}.
\]

\section{Strict growth, stabilization and the limit}

\term{Monotonicity and common zeros}Keep $h_1,\ldots,h_{r-1}$ fixed. Increasing $h_0$ increases only the zero count and $p=h_0+h_1$. For any such ordered profile the two-level polynomial $f$ exists uniquely. Indeed the $r$ equations for its lower coefficients and two levels are nonsingular by the rank argument of Section 2 on alternating representatives. The midpoint argument and the identity $H=rW$ apply. Let $G(t)=\int_0^t f(s)\,ds$. Freezing the multipliers at the evaluation point gives
\[
 \frac{dW}{dp}=s_Y[G(c)-c f(c)]=-s_Y\int_0^c s f'(s)\,ds>0 .\tag{5}
\]
Indeed, differentiating the $Y$ mass gives $\sum_{v\in Y}n_v v'=-c$ over distinct positive nodes. The corresponding sum on $X$ vanishes. In differentiating the signed sum of $G$, the coefficient of the changing multiplicity adds $s_YG(c)$, and all moving nodes together contribute $-s_Ycf(c)$. The matched lower moments remove all the frozen lower terms. This proves the formula and the sign follows from the first outer interval. An integer increment of $h_0$ in a trimmed optimizer therefore strictly improves it. Even one common zero before trimming would contradict maximality. This proves strict growth in $m$ and completes the enumeration (3) with $n=m$.

\term{Analytic extension}Put $t=1/p$. Let $A$ denote the positive entries of $X$, and $B$ those of $Y$ other than the initial block. Put $h=1-p_1(B)$, so $c=th$. The reduced system is
\[
 p_1(A)=1,\qquad p_i(A)-p_i(B)-t^{i-1}h^i=0\quad(2\le i<r). \tag{6}
\]
At $t=0$ use the partition lemma with weight $x$, $r-2$ knots and heights $h_1,\ldots,h_{r-1}$. The signed tail count $\#\{A_i>x\}-\#\{B_i>x\}$ starts at $h_1$ and alternates with these magnitudes. Thus its weighted moments give (6) after dilating to unit $A$ sum. Its unweighted integral $h$ is positive. Multiplication by $\prod_{i=2}^{r-1}(1-x/v_i)$ does not change that integral by orthogonality and makes the integrand positive almost everywhere up to $v_r$.

A row dependence at $t=0$ gives a polynomial of degree $\le r-2$ with zero constant term, zero on $B$ and constant on $A$. Including the formal zero before $v_2,\ldots,v_r$ gives $r$ alternating representatives. Midpoint crossings or interpolation exclude any nonzero dependence. The regular solution extends analytically to small $t$, preserving strict order and slack. For $t>0$ it coincides with the unique profile. In particular a branch is analytic in $1/m$ at zero since $t=1/(m-\# B)$. The coefficient matrix for $f$ stays nonsingular by the same alternating argument. At the limiting nodes $0,v_2,\ldots,v_r$ the first and last nodes are outside the midpoint roots, so $f'(0)\ne0$. Substituting $s=cu$ in (5) and using $dp/dt=-1/t^2$ gives $-dW/dt=h^2|f'(0)|/2>0$ at the limit.

\term{Eventual expansion}The midpoint polynomial is monic with $r-1$ roots in $[0,1]$. Each of the $r-1$ products in its derivative has absolute value at most one there, so $|f'|\le r-1$. Consecutive positive optimizer values are separated by at least $rM_{r,r}/(r-1)>0$. All values after the first are bounded below by this number. By (3) and the unit sums, $h_j\le n_{j+1}\le (r-1)/(rM_{r,r})$ for $1\le j<r$. Hence only finitely many tuples $(h_1,\ldots,h_{r-1})$ can maximize. All these tuples become admissible once $m>\sum_{i=1}^{r-1} h_i$ for every tuple. Two analytic functions near zero either agree as germs or have a fixed strict order just to its right. The eventual maximum is one analytic germ, giving a convergent expansion in integer powers of $1/m$.

\aside{\textbf{Corollary.}\quad For every fixed $r\ge2$ there is an analytic function $\Phi_r$ near zero with $\MM=\Phi_r(1/m)$ for all sufficiently large $m$. Its derivative at zero is strictly negative. The set of maximizing tuples $(h_1,\ldots,h_{r-1})$ stabilizes, possibly with ties. In particular,
\[
 M_{m,r}=L_r-C_r/m+O(m^{-2}),\qquad
 C_r=\tfrac12 h^2|f'(0)|>0 ,
\]
where the right side uses the limiting data of any eventually maximizing profile and $L_r=\Phi_r(0)$. For example $\Phi_2(x)=(1-x)/2$ follows from $X=(0,\ldots,0,1)$ and uniform $Y$.}

\term{Mass formula for the correction}Let $N_X$ be the number of positive entries of $X$ counted with multiplicity in the stabilized profile. At $t=0$ the limiting polynomial satisfies $f(0)=0$. Its level on $B$ is zero and its level on $A$ is $s_XrL_r$. From (6), the sums of every power from 2 through $r-1$ agree at the limit, whereas the first sums differ by $h$. Applying this to the polynomial $f$ itself gives
\[
 h f'(0)=\sum_{a\in A} f(a)-\sum_{b\in B} f(b)
 =s_X N_X r L_r,\qquad C_r=\frac{rN_X}{2}\,hL_r .
\]
The sums here include repetitions. This identity also covers $r=2$ when $B$ is empty. It needs only the limiting lists to compute the first correction.

\term{The limit set}Take the closure of the union of the finite unit-mass images $(p_2,\ldots,p_r)$. It consists of images of finite or countable positive lists of sum at most one, including the empty list. In decreasing order the tail past $N$ contributes at most $(N+1)^{1-j}$ to $p_j$ for $j\ge2$. Coordinatewise subsequences therefore suffice for one inclusion. For the reverse, truncate and spread any unused mass over arbitrarily many equal entries.

The maximum normalized vertical width of the closure is $\lim_m\MM$. Inclusion gives one inequality. For the converse take any matched closure pair with positive width. Scale both lists by a factor less than one to give both positive slack. Select $r-2$ different positive values across the lists, one entry at each. Fewer would force zero difference by Vandermonde invertibility applied to the signed counts weighted by $x^2$. Truncate while retaining these entries. For each truncated sum $S$ add $N$ copies of $(1-S)/N$. This adds $(1-S)^j N^{1-j}$ to each $j$th moment.

Treat the other truncated sums and moments and $1/N$ as parameters. For clarity, with selected entries $u$, the corrected residual in degree $j$ is
\[
 p_j(A_{\rm tr})-p_j(B_{\rm tr})
 +\tau^{j-1}\big[(1-S_A)^j-(1-S_B)^j\big],\qquad \tau=1/N,
\]
where the truncated lists and sums include $u$. At the limiting parameters $\tau=0$ and the original scaled entries, the residuals vanish. The Jacobian in the selected entries for degrees $2,\dots,r-1$ is Vandermonde up to nonzero row and column factors. Small corrections restore exact matching while preserving the slacks. Pad to equal lengths and let the scaling factor approach one. For $r=2$ no matching corrections are needed.

\section{Order five reduces to 21 profiles}
By (3) the heights are $(z,P,k-P,s-1,1)$, with $1\le P<k$, $s\ge2$, $z=m-k-s\ge1$. Thus
\[
 X=(\pow0z,\pow ak,\pow bs),\qquad
 Y=(\pow c{z+P},\pow d{k-P+s-1},e),\qquad 0<c<a<d<b<e.
\]
Here $X$ has the lower level. Since $a,b$ are repeated we have $f'(a),f'(b)\ge0$. The monic quartic $f-\lo$ factors with roots $u,a,w,b$, where $c<u\le a$ and $d<w\le b$. Indeed the quartic is positive at $c,d$. Each simple root at $a$ or $b$ has positive derivative, so there must be a preceding root in the indicated gap. A vanishing derivative supplies a second copy of the root itself. These exhaust its degree.

Put $U=(u+a)/2$, $V=(w+b)/2$ and $\rho=U/V$. Then $kU+sV\le1$. Evaluating at $c$ and $d$, and bounding each pair of distances by its arithmetic mean, gives
\[
 5W\le U^2V^2,\qquad 5W\le(d-U)^2(V-d)^2\le(V-U)^4/16.
\]
Consequently
\[
 W\le\frac{\min\{\rho^2,(1-\rho)^4/16\}}{5(k\rho+s)^4}.
\]
This bound decreases in either count. For $(k,s)=(8,2),(2,3)$ its maximum occurs at $\rho_0=3-2\sqrt2$. Indeed the first quotient increases up to the switch since $k\rho_0<s$, and the second decreases thereafter. Using $0.171572<\rho_0<0.171573$ gives an upper bound strictly below $0.00004819$ in both cases. At $m=6$ the feasible profile $(k,P,s)=(2,1,2)$ exceeds this threshold by Section~8. By padding, all $k\ge8$ or $s\ge3$ are excluded whenever admissible. This leaves $s=2$, $2\le k\le7$ and $1\le P<k$, hence 21 labels $(k,P)$. The proposed winners have $P=k-1$.

\section{Order six reduces to 42 profiles}

Now $s_X=+1$ and $s_Y=-1$. Use the notation
\[
 \begin{gathered}
 (h_0,\ldots,h_5)=(z,P,k-P,Q,s-Q,1),\quad z=m-k-s-1,\\
 X=(\pow{0}{z},\pow{a}{k},\pow{b}{s},e),\qquad
 Y=(\pow{c}{p},\pow{d}{R},\pow{g}{T}),\\
 p=z+P,\quad R=k-P+Q,\quad T=s+1-Q,\qquad
 0<c<a<d<b<g<e .
 \end{gathered}
\]
A label $(k,P,s,Q)$ requires $1\le P<k$, $1\le Q<s$ and $m\ge k+s+2$ at integer size. 

\term{Three products}For a maximizer the monic quintic $f-\hi$ has roots $u,a,w,b,e$ with $c<u\le a<d<w\le b<g<e$. Indeed $a,b$ are repeated, so their derivatives are nonpositive. Immediately to the left of each negative-slope root the polynomial is positive, whereas it is negative at the preceding low node. A zero derivative supplies a double root. The five roots so obtained account for the entire degree. Put $U=(u+a)/2$, $V=(w+b)/2$. Then $kU+sV+e\le1$. At each of $c,d,g$, the absolute root product is $H=6W$. By the arithmetic--geometric mean inequality applied to each close pair,
\[
 6W\le \min_{x\in\{0,d,g\}}(x-U)^2(x-V)^2(e-x).
 \tag{7}
\]
For the first product replacing $c$ by zero can only increase the bound.

\term{Linear bounds}Use the following six reference positions in increasing order.
\[
 (0,U,d,V,g,e)\quad\longleftrightarrow\quad(0,38,138,262,362,400).
\] At each $x=0,d,g$ form five distances $l_j$ to $(U,U,V,V,e)$ and their reference lengths $b_j$. In all three rows $\prod b_j<133^5$. Thus $(6W)^{1/5}\le L_x=(133/5)\sum_j l_j/b_j$. The table records weights with denominator 1000 and a bound $\lambda$. The scaled upper bounds are rounded up.
\begin{center}
\renewcommand{\arraystretch}{1.14}
\begin{tabular}{@{}ccrrrcrr@{}}
\toprule
$k_0$&$s_0$&$w_0$&$w_d$&$w_g$&$\lambda$&$10^6\lambda^5/6$&first $m$\\
\midrule
10&2&795&158&47&0.103&1.932124&14\\
4&3&477&498&25&0.100&1.666667&9\\
2&4&372&628&0&0.090&0.984150&8\\
\bottomrule
\end{tabular}
\end{center}
In the five nonnegative consecutive gaps the coefficients of $\sum_x w_x L_x/1000$ are bounded by $\lambda(k_0+s_0+1,s_0+1,s_0+1,1,1)$. This gives $W\le\lambda^5/6$ for $k\ge k_0,s\ge s_0$. The feasible values of labels $(3,2,2,1)$ at size 14 and $(2,1,2,1)$ at sizes 9 and 8 exceed $1.943,1.735,1.677$ in the same scaled units. Monotonicity excludes the three entire regions. The survivors are $s=2,\ 2\le k\le9$ and $s=3,\ 2\le k\le3$. The $P,Q$ choices give $36+6=42$ labels.

\section{A single certificate for both orders}
\subsection{Reduced equations and root bounds}
Each retained label has a unique ordered solution by Section~4. Use the following coordinates, taking $t=0$ at infinity. At order five let
\[
 R=k-P+1,\quad p=m-R-1,\quad t=1/p,\quad x=(a,d,e),\quad
 b=(1-ka)/2,\quad h=1-Rd-e .
\]
At order six use $R,T,p$ from Section~7 and put
\[
 t=1/p,\quad x=(a,d,b,g),\quad e=1-ka-sb,\quad h=1-Rd-Tg.
\]
In both cases $c=th$. With positive nodes in increasing order and ignoring the zero block, the weights of $X-Y$ are
\[
 (-p,k,-R,2,-1)\quad\text{or}\quad(-p,k,-R,s,-T,1).
\]
At infinity replace the first weight by zero. For powers $i=2,\ldots,r-1$ the resulting residuals are polynomials in $x$ at each tested parameter. The construction imposes the mass constraints exactly at finite size. At the limit $h>0$ gives the missing mass from Section~5. Formula (4) becomes
\[
 W=\frac{(1-Pt)h}{r}\prod_{j=2}^r v_j.
\]

The file \textsf{proposals.json} contains rational centers $x_0$. Write $x=x_0+10^{-52}y$ for $\|y\|_\infty\le1$. Clear denominators row by row. The polynomial residual has the form $G(y)=b_0+Jy+R_0(y)$. Each scaled node is $N+E y$, with $N\ge0$ and row vector $E$. Put $U=\|E\|_1$. For a term $n(N+Ey)^i$ the absolute nonlinear remainder is bounded by
\[
 |n|\big((N+U)^i-N^i-iN^{i-1}U\big).
\]
Summing by equation gives a vector $D$. For $A=\operatorname{adj}(J)$ the checker verifies $AJ=(\det J)I$, $\det J\ne0$, and the componentwise strict inequality
\[
 |A b_0|+|A|D<|\det J|\,\mathbf 1 .
\]
The map $y\mapsto y-J^{-1}G(y)$ takes the cube into its interior. Brouwer's fixed point theorem yields a root. Positivity of $h$, strict ordering and the first-node condition are checked throughout the cube. The partition argument gives global uniqueness in the prescribed order. Products of lower and upper bounds enclose the width. All 834 widths have enclosure length below $10^{-48}$.

\subsection{Covering every integer}
A label is eligible starting at $k+3$ for order five and $k+s+2$ for order six. The checker constructs the candidate sets from the count bounds, independently of the supplied centers. It checks the quartic cutoffs and, for the three quintic cutoffs, the five extreme rays of the cone of ordered positions. The latter are obtained by setting a single consecutive gap to one and the rest to zero. At the base sizes the enclosures contain $1/25000$ and $1/(16\cdot6^6)$, respectively.

In a band $[l,u]$ the proposed winner is available throughout. Use its lower width bound at $l$. For any other label eligible somewhere in the band first try its upper bound at infinity. If needed on a finite band, use its upper bound at $u$. Strict growth along each fixed profile makes either successful comparison valid throughout the eligible part of the band. Every comparison is strict.

\begin{center}
\begin{tabular}{crrrr}
\toprule
Order & Labels & Cubes & Bands & Rival comparisons\\\midrule
5 & 21 & 707 & 36 & 650\\
6 & 42 & 127 & 16 & 493\\\bottomrule
\end{tabular}
\end{center}
At order five use singletons from 5 through 39, then $[40,\infty)$. At order six the successive left endpoints are
\[
 6,7,8,9,10,11,13,15,21,26,36,51,76,111,181,300 .
\]
Each band ends immediately before the next one and the last is unbounded. The winners in order five are $(2,1)$ then $(3,2)$, and in order six $(2,1,2,1)$ then $(3,2,2,1)$, changing at 13 and 11. Strict comparison against all other retained labels and uniqueness within the winning label prove Theorem~1. \hfill$\square$

\term{How close are the comparisons?}The file \textsf{ledger.csv} records all 1,143 inequalities. After outward rounding on the $10^{-25}$ grid the smallest certified margins are
\[
\begin{array}{ccl}
r&\text{band}&\text{lower bound on margin}\\
5&13&2.47687524501742287\,10^{-8}\\
6&[300,\infty)&9.603320839011420\,10^{-10}.
\end{array}
\]
The first comparison is against $(2,1)$ at thirteen. The second compares $(3,2,2,1)$ at 300 with the limit of $(4,3,2,1)$. A band margin need not equal the difference at a single dimension.

\term{Large dimensions}In both winning tails $N_X=r$. Evaluating the mass formula on the limiting cubes gives the following rounded values.
\[
\begin{array}{crrr}
r & 10^6 L_r & h & 10^6 C_r\\
5 & 66.938359 & 0.09974161 & 83.456747\\
6 & 2.186901 & 0.05759463 & 2.267168
\end{array}
\]
Here $h$ is the total limiting mass of the smallest block in $Y$, not the mass of one coordinate. The stated expansion is asymptotic and supplies no explicit bound on the remainder at a given $m$.

\section{Recovery and scope}
By Newton's identities $\Delta e_r=(-1)^{r-1}\Delta p_r/r$ whenever the lower power sums match. The same observations are therefore equivalent to the lower elementary coefficients. On a fixed nonempty fiber the midpoint of the two attainable extremes minimizes the worst absolute error, because any estimate is at least half their distance from one of them. At total mass $S>0$ homogeneity gives the global minimax errors
\[
 \frac{rS^r}{2}M_{m,r}\quad\text{for }p_r,\qquad
 \frac{S^r}{2}M_{m,r}\quad\text{for }e_r.
\]
These statements concern exact data. They give neither a noise model nor a stability estimate. The stabilization argument gives no explicit onset for arbitrary order and permits identical analytic branches. The integer classifications do not assert that two prescribed real-weight branches cross only once.

\term{Reproducibility}
The separate computational companion contains \textsf{check.py}, rational proposals and expected output. Run \textsf{python3 -I -S -B check.py} from that directory with Python 3.10 or newer. A proposal key gives the digits $k,P$ or $k,P,s,Q$, followed by a slash and the dimension or \textsf{inf}. The vectors use the coordinate order of Section~8.1. No numerical solver or third-party library is needed. The program \textsf{audit.py} exports the comparison ledger and bounds the limiting constants. The program \textsf{reconcile.py} compares the enclosures from the two methods and runs negative controls. The arithmetic verifies the finite inequalities conditional on the analytic reduction. Computer checks do not validate the analytic proof.

\term{Reconstructing proposals}
The ordered equations permit a computation without a stored initial guess. For a finite label use the full height vector in (3). For its limit delete the first height. Call the resulting vector $b_0,\ldots,b_{n-1}$, put $u_0=0,u_n=1$, and start the interior knots at
$u_i=(1-\cos(\pi i/n))/2$. These are the equal-height knots by the base construction in Section~4, after division by the largest value. At continuation parameter $\alpha\in[0,1]$ take $B_i=1+\alpha(b_i-1)$. Set $\theta=0$ for a finite label and $\theta=\alpha$ for its limit. For $j=1,\ldots,n-1$ solve
\[
 \sum_{i=0}^{n-1}(-1)^i B_i
 \bigl[K_j(u_{i+1})-K_j(u_i)\bigr]=0,\qquad
 K_j(u)=(1-\theta)\frac{u^j}{j}+\theta\frac{u^{j+1}}{j+1}.
\]
The proof of the partition lemma applies throughout since the interpolated density is strictly positive on the open interval. For numerical proposals, take Newton steps in the interior knots at the next parameter, halving a failed continuation step if order or convergence is lost. At $\alpha=1$ rescale by the reciprocal of the $X$ mass. The limiting calculation uses only the positive entries in $A$ from (6). Keep the coordinates of Section~8.1. Convergence of this proposal procedure is not an assumption of the arithmetic proof. Every returned center must pass an exact test.

The program \textsf{regenerate.py} implements this construction with 112 decimal digits, using only the parameter keys as data. All 834 reconstructed centers pass both enclosure tests. The separate archive \textsf{STRING-P2-v1.0.0-Companion.zip} is identified by the following SHA-256 digest, with the two lines concatenated.
\begin{center}\small
\texttt{5b3eb9ca06c37f1fed862a2f289e7c86}\\
\texttt{db963e91478c4cc9cd48a981908fc471}
\end{center}

\term{Review and AI disclosure}
This work was prepared with extensive generative AI assistance in mathematical exploration, proof development, code generation and writing. Independent review of the argument and the certificate remains pending. No formal verification or claim of priority is made.

\section*{Guide to the finite comparisons}
For example, at order five and dimension thirteen, $X$ has eight zeros, three copies of $a$ and two copies of $b$. The positive list $Y$ has ten copies of $c$, two copies of $d$ and one $e$. In the checker the key is \textsf{32/13}. The matching conditions reduce to
\[
 3a^i+2\left(\frac{1-3a}{2}\right)^i
 -2d^i-e^i-\frac{(1-2d-e)^i}{10^{i-1}}=0
 \qquad (i=2,3,4).
\]
The entries in the last two columns in the following table are integer bounds on $10^{18}W$. Each row uses two distinct labels at the same dimension.
\begin{center}
\begin{tabular}{ccrr}
\toprule
$r$ & $m$ & Lower bound for winner & Other label, upper bound\\\midrule
5 & 12 & 57631765815899 & 57041735246506\\
5 & 13 & 58093232449917 & 58068463697468\\
6 & 10 & 1773890819360 & 1758164157731\\
6 & 11 & 1826777022977 & 1800369181697\\\bottomrule
\end{tabular}
\end{center}
At order six the winning label at eleven is \textsf{3221}. Its width at eleven is compared even with rivals that first become admissible at twelve, since the same band covers both dimensions. At the unbounded end the certificate needs only one finite winning lower bound and the limiting upper bounds of all retained rivals. These comparisons do not give a positive separation from arbitrary nearby feasible pairs.

\term{Second arithmetic check}
The companion \textsf{second.py} uses the same proposals but retains every positive node as a variable. At infinity omit the formal zero and the second sum equation. Round each node to the nearest multiple of $10^{-45}$ and use cubes of radius $10^6$ in these integer units. For a moment row of degree $i$ with signed counts $n_j$, the row sum of Jacobian variation is bounded by
\[
 \sum_j i|n_j|\big((z_j+10^6)^{i-1}-z_j^{i-1}\big)
\]
at the scaled center $z$. Denote these bounds by $D$, with zeros for linear rows. For the scaled equations $F$ and $B=F'(z)^{-1}$ the test $|BF(z)|+10^6|B|D<10^6\mathbf1$ proves contraction into the cube. Direct power differences give the widths. This program repeats the comparisons on the surviving profiles. It shares the analytic reduction and does not repeat the pruning checks.


\begin{thebibliography}{9}
\bibitem{vandermonde} J. Acevedo, G. Blekherman, S. Debus and C. Riener,
The wonderful geometry of the Vandermonde map, \emph{Found. Comput. Math.} \textbf{26} (2026), 2005--2051. \href{https://doi.org/10.1007/s10208-025-09718-6}{doi:10.1007/s10208-025-09718-6}.
\bibitem{harremoes} P. Harremo\"es, Joint range of R\'enyi entropies, \emph{Kybernetika} \textbf{45} (2009), 901--911. \href{https://arxiv.org/abs/0904.2477}{arXiv:0904.2477}.
\bibitem{lien} A. Lien and R. Schabert, Shellable slices of hyperbolic polynomials and the degree principle. \href{https://arxiv.org/abs/2402.05702}{arXiv:2402.05702}.
\bibitem{pinkus} A. Pinkus, A simple proof of the Hobby--Rice theorem, \emph{Proc. Amer. Math. Soc.} \textbf{60} (1976), 82--84.
\bibitem{four} A. Sadahiro, Sharp fourth-moment widths of equal-weight nonnegative moment fibers, \href{https://hexagonmath.org/2612.02019v1}{Hexagon 2612.02019v1} (2026).
\end{thebibliography}
\end{document}